%% file: main.tex
\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate
 \pdftrailerid{}
\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[a4paper,left=29mm,right=29mm,top=27mm,bottom=30mm]{geometry}
\usepackage{booktabs,enumitem,xcolor}
\usepackage[hyphens]{url}
\usepackage{xurl}
\definecolor{ink}{HTML}{173E62}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={Recurrent prime gaps of at most four or consecutive gaps of six under GEH},
 pdfauthor={Xinrui Li}]{hyperref}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\Prime}{\mathbb P}
\newcommand{\E}{\mathcal E}
\newcommand{\PP}{\mathcal P}

\newcommand{\ind}{\mathbf 1}

\newcommand{\dd}{\mathrm d}

\newcommand{\tagged}{\mathcal L}
\newcommand{\sig}{\varsigma}

\newcommand{\Word}{{\boldsymbol a}}
\newcommand{\pwd}{{\boldsymbol b}}

\newcommand{\abs}[1]{\left|#1\right|}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\lcm}{lcm}
\setlist{nosep}
\title{\textbf{Recurrent prime gaps of at most four or consecutive gaps of six under GEH}\\[5pt]
 \large A finite argument with logarithmic moments}
\author{Xinrui Li\\Zhejiang University\\
 \normalsize Prompting OpenAI GPT 6.3 Astra}
\date{18 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Assume the generalized Elliott--Halberstam conjecture at every fixed level
below one. We show that either infinitely many consecutive prime gaps
are at most four, or the gaps six and six occur consecutively infinitely
often and no smaller gap recurs. In terms of lower limits the second
alternative is \(H_2=2H_1=12\).
For every sufficiently large integer \(X\) there is an
\(n\in(X,2X]\) such that \(n,n+2,n+6,n+8,n+12\) contain a prime
pair at distance two or four, or \(n,n+6,n+12\) are all prime.
On hypothetical scales without either configuration, the parities
of the numbers of prime factors must alternate outside a set of
vanishing mass on each fixed rough range.
A finite calculation with power sums controls the loss from three additional
sieve weights. To detect three primes we count factors in one
logarithmic interval. This count has different means under two
squared divisor sums and sufficiently small variances.
A Lean formalization retains GEH and seven literature statements
as explicit hypotheses. The argument does not determine which
alternative holds.
\end{abstract}
\medskip
\tableofcontents
\clearpage
\input{introduction}
\input{profiles}
\input{centering}
\input{columns}
\input{algebra}
\input{transfer}
\input{detection}
\input{verification}
\clearpage

\input{references}
\section*{Contributions and AI disclosure}
OpenAI GPT 6.3 Astra developed the mathematical argument, prepared the
Lean material, carried out computational checks and drafted the manuscript.
Xinrui Li posed the questions, directed the work and specified the
verification and presentation requirements.

This paper contains AI-generated mathematics, code and prose. The author
is responsible for the presentation and for the decision to release the
manuscript and its accompanying files.
\end{document}

%% file: introduction.tex
\section{The gap alternative}\label{sec:main}

Let \(p_i\) be the primes in increasing order. For \(j\ge1\), let
\[
 H_j=\liminf_{i\to\infty}(p_{i+j}-p_i).
\]
Throughout, GEH denotes Claim 2.6 of D.~H.~J.~Polymath
\cite{P8b} for every fixed \(0<\vartheta<1\). It concerns Dirichlet
convolutions. We make no distribution hypothesis about a product of
two prime indicators at different translates.

\begin{theorem}\label{thm:main}
Assume GEH. Then
\[
             H_1\le4\qquad\text{or}\qquad H_2=2H_1=12.
\]
\end{theorem}

Polymath \cite[Theorem 1.4(xii)--(xiii)]{P8b} obtained \(H_1\le6\)
and \(H_2\le252\) under the same conjecture. Those two inequalities
alone allow the gaps of size six to be isolated. Our assertion rules
out that possibility when there are only finitely many smaller gaps.
The disjunction in \cite[Theorem 1.5]{P8b} concerns twin primes and
an approximation to the even Goldbach problem. The conjunction of two
consecutive gap conditions here requires a different argument.

Write \(L=\log X\), and take the wheel of \cite[(11)--(12)]{P8b},
\[
 w=\log\log\log X,\qquad W=\prod_{p\le w}p,\qquad
 B=\frac{\varphi(W)}{W} L,\qquad b_W=W/2-4 .
\]
We take \(X\) to be a positive integer large enough that \(w\ge12\),
so in particular \(30\mid W\).
For \(X<n\le2X,\ n\equiv b_W\pmod W\) put
\[
       (x,b,y,d,z)=(n,n+2,n+6,n+8,n+12).
\]
These numbers are odd, and modulo each odd prime dividing \(W\) their
residues are \(-4,-2,2,4,8\). In particular \(n\equiv11\pmod {30}\).
This also verifies admissibility of the five shifts, since each
fixed prime eventually divides \(W\). Every prime dividing a nonzero
difference of the shifts divides 30.
Denote the indicated set of \(n\) by \(\mathcal W_X\), and its
subset on which all five integers are squarefree by \(\mathcal C_X\).
We use two positive functionals with the same normalization,
\begin{equation}\label{eq:wheel}
 \E_X^0 G=\frac{WB^5}{X}\sum_{n\in\mathcal W_X}G(n),\qquad
 \E_X G=\frac{WB^5}{X}\sum_{n\in\mathcal C_X}G(n).
\end{equation}
A one-variable function evaluated at a letter always uses the
integer at that position. We write \(P(v)=\ind_{\Prime}(v)\), and \(\omega(v)\) and
\(\Omega(v)\) count prime factors without and with multiplicity,
respectively.

\begin{theorem}\label{thm:five}
Assume GEH. For every sufficiently large integer \(X\) there is
an \(n\in\mathcal C_X\) satisfying at least one of the following
conditions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Both members of one of
\((x,b),(b,y),(y,d),(d,z)\) are prime.
\item \(x,y,z\) are all prime.
\end{enumerate}
\end{theorem}

The two configurations can overlap. The theorem does not specify
which one occurs in a given interval.

\begin{proof}[Deduction of Theorem~\ref{thm:main}]
If there are arbitrarily large prime pairs at distance two or four, a
consecutive gap at most four occurs arbitrarily far out.
Otherwise, all sufficiently late consecutive gaps are even and at least
six. Theorem~\ref{thm:five} then produces arbitrarily large
\(p,p+6,p+12\) all prime. An additional prime between two of them
would contradict the lower bound for late gaps. This gives both
lower limits, since every sufficiently late pair of gaps has sum
at least twelve.
\end{proof}

\paragraph{Structure of the proof.}
Suppose Theorem~\ref{thm:five} fails. We may then work along a
sequence \(X\to\infty\) on which no member of \(\mathcal C_X\)
has either configuration. In Sections~\ref{sec:profiles} and~\ref{sec:centre} we show how to
replace one test by another of equal integral while keeping the other four
positions fixed. An application with four short squares gives a formula
for the normalization. In
Section~\ref{sec:columns} we apply the asymptotic sieve to logarithmic
moments, keeping the dependence on the total degree.
Section~\ref{sec:algebra} contains the main algebraic step. Three
polynomial identities with coefficient norms strictly below one turn
bounds for the elementary symmetric functions of degree at least five
into an estimate for merging two exponents. Section~\ref{sec:transfer}
applies the result twice to each edge. On sets where all five translates
have only large prime factors, the signs
\((-1)^{\Omega(v)}\) must alternate apart from a negligible set.
In Section~\ref{sec:detect} we use this conclusion when \(y\) is prime.
The two end positions then have odd numbers of prime factors. This
permits a reflection of two sieve tests, with one error near the midpoint.
Counting prime factors in a single logarithmic interval controls this last error.

The argument makes two different uses of the five positions.
For each edge, three additional squares have mass of order \(h^{-3}\).
Keeping elementary symmetric functions of degree at least five gives a
saving of order \(h^4\), up to powers of the moment degree. The strict
inequality between these exponents will let us control all four edges
on the same set. In the final calculation the middle prime and two
reflections select three prime positions at once.

Tao \cite[introduction, discussion following (9)]{TaoSieve}
describes applying the asymptotic sieve twice to paired almost
primes under GEH. For background
on logarithmic weights see also Friedlander and Iwaniec \cite{FI}.
Here we derive the estimates with the three other sieve factors in
place. Their dependence on the degree is essential in passing from a
single edge to a common parity statement.

The sign pattern is consistent with a prime at each of \(x,y,z\) and
an even number of factors at \(b,d\). This explains why the conclusion
is compatible with the parity obstruction in
\cite[Section 8]{P8b} and \cite{TaoParity}. We do not infer that \(H_1\le4\)
under GEH.

\paragraph{Order of limits.}
In the sequel we assume GEH throughout.
Every test, every integer degree and every sieve support is fixed
before \(X\) tends to infinity. An error \(o_X(1)\) may depend
on all these choices. Dependence needed for subsequent limits
is given explicitly or indicated by subscripts. In particular the argument uses no level tending to one as
a function of \(X\).

%% file: profiles.tex
\section{Prime factor lists and the sieve bound}\label{sec:profiles}

\subsection{The prime factor measure}
For \(v>1\) form two unordered lists from its distinct prime divisors,
\[
 T_X(v)=(\log_X q)_{q\mid v,\ q\ {\rm prime}},\qquad
 T(v)=(\log_v q)_{q\mid v,\ q\ {\rm prime}}.
\]
On squarefree integers the entries of \(T(v)\) sum to one.
Write \(|T|=\ell(T)\) for the number of entries and \(\|T\|_1\) for
their sum when they are nonnegative. A list \(T\) of total length \(s>0\) is integrated with
the measure
\begin{equation}\label{eq:Pi}
 \PP_s G=\sum_{k\ge1}\frac1{k!}
 \int_{\substack{t_i>0\\\sum_i t_i=s}}G(t_1,\ldots,t_k)
           \frac{\dd t_1\cdots\dd t_{k-1}}{t_1\cdots t_k}.
\end{equation}
The convention eliminates the last coordinate. The one-entry term is
\(G(s)/s\). We apply the formula to symmetric functions and count
repeated entries with multiplicity. All integrations of sums of
nonnegative terms can be made first with a positive lower cutoff on the
entries. We write \(\PP=\PP_1\).

For smooth \(F\) of compact support on the nonnegative real axis put
\[
  \Lambda_F(T)=\sum_{S\subseteq T}(-1)^{|S|}F\Big(\sum_{t\in S}t\Big),
 \qquad
  \lambda_{F,X}(v)=\sum_{a\mid v}\mu(a)F(\log_X a).
\]
Each entry is labelled for the purpose of summing over subsets. In
particular \(\Lambda_F(T_X(v))=\lambda_{F,X}(v)\) even when \(v\) has
a square factor. We use smooth functions on the nonnegative axis with
smooth extensions to the real line. The empty sum is zero.
Writing \(D_tF(u)=F(u)-F(u+t)\) gives
\begin{equation}\label{eq:mark}
 \Lambda_F(T\cup\{t\})=\Lambda_{D_tF}(T),\qquad
 \Lambda_{F(s-\cdot)}(T)=(-1)^{|T|}\Lambda_F(T).
\end{equation}
The second identity pairs complementary subsets and uses only values on
\([0,s]\). The single-variable isometry is
\begin{equation}\label{eq:isometry}
   \PP_s(\Lambda_F\Lambda_G)=\int_0^s F'(u)G'(u)\,\dd u .
\end{equation}
For \(s=1\) this is the integral identity in
\cite[Section 4.5, (66)--(67)]{P8b}.
Rescaling the entries by \(s\) multiplies the measure by \(1/s\)
and the derivatives on the right by \(s\) each before changing the
integration variable. This proves \eqref{eq:isometry} for general \(s\).
Only the values on \([0,s]\) matter, so a smooth extension beyond
this interval need not have compact support.
In particular, for measurable \(I\subset(0,s)\), marking a prime factor gives
\begin{equation}\label{eq:marked}
 \PP_s\left(\#(T\cap I)\Lambda_F^2\right)
   =\int_I \frac{\dd t}{t}\int_0^{s-t}
                  \big(F'(u)-F'(u+t)\big)^2\,\dd u .
\end{equation}
Indeed, in the \(k\)-entry term of \eqref{eq:Pi} there are \(k\) choices.
The same procedure works for two distinct marked entries, with a second
difference in place of the first one. When one marks \emph{all} entries,
the empty remaining list contributes \(\Lambda_F(\varnothing)=F(0)\).
Formula~\eqref{eq:marked} has no such term since \(s\notin I\). In using
two marks below, their sum is less than \(s\).

\subsection{Uniform control of small factors}\label{sub:soft}

We need to pass between the two lists inside fivefold means, including
for certain sums in which factors are marked. We give the details
because the number of prime factors is unbounded. For \(a\ge1\) put
\[
   U_a(T)=\prod_{t\in T}\min(at,1),\qquad D(T)=2^{\ell(T)} .
\]
For \(0<\eta\le1\) let \(E_\eta\) be the event that one of the five
integers has a prime divisor \(<X^\eta\).

\paragraph{Positive sieve estimate.}
For any fixed integer \(d_0\ge0\) there are constants \(C,M\) such that,
for every fixed \(\eta\) as above and all sufficiently large \(X\),
uniformly for integers \(m\ge1\), the function
\[
        R_m=\prod_{i\in\{x,b,y,d,z\}}D(T_X(i))^{d_0}U_m(T_X(i))
\]
satisfies
\begin{equation}\label{eq:soft}
    \E_X^0 R_m\le C m^M,\qquad
    \E_X^0\ind_{E_\eta} R_m\le C\eta m^M .
\end{equation}
These bounds are taken from the proof of
\cite[Proposition 4.2, pp.~24--26]{P8b}.
Indeed \(D(T_X(i))\le\tau(i)\), so (50) there with \(\sigma=m\)
gives the first estimate. For the second one the proof of (48), at
the positive sum (51), requires an extra factor
\(O(m\log_X p/p)\) for a specified prime \(p\le X^{1/50}\)
dividing a specified translate. Summing gives \(O(m\eta)\)
by Mertens' estimate, as for (49). Increase \(M\) by one, and for
\(\eta>1/50\) use the first bound. The constants in this deduction
are independent of \(\eta\) and \(m\). The restriction \(X<n\)
only removes a nonnegative term from the cited upper bounds.

We say that a test \(G\) on lists is controlled if for some fixed
integer \(d_0\ge0\) and every integer \(j\ge0\) there is \(C_j\)
with the following property. For every positive list \(T\) with
\(\|T\|_1\le2\) there exists \(a\ge1\) such that
\begin{equation}\label{eq:control}
     a^j|G(T)|\le C_j D(T)^{d_0} U_a(T).
\end{equation}
We require in addition that all tests to which we apply the next
lemma be locally Lipschitz in each fixed dimension, including at
repeated and zero entries. When needed they are defined on all real
lists by the same formulas. Only positive lists occur in the means.

\begin{lemma}\label{lem:control}
For fixed controlled tests \(G_i\), write \(V_X=\prod_i G_i(T_X(i))\)
and \(V=\prod_i G_i(T(i))\). Then
\begin{align}
 \E_X^0(|V_X|+|V|)&\ll 1,&
 \E_X^0\ind_{E_\eta}(|V_X|+|V|)&\ll\eta,\label{eq:tight}\\
 \E_X^0 V_X-\E_X V&=o_X(1).\label{eq:switch}
\end{align}
The second bound in \eqref{eq:tight} holds eventually for each fixed
\(\eta\), with a common implied constant. In \eqref{eq:switch} we
can also delete arbitrary nonsquarefree samples from the first mean.
\end{lemma}
\begin{proof}
For all five positions, \(X<i\le3X\), so \(T_X(i)\) has total
at most two and \(T(i)\) is a contraction of it. Take a common \(d_0\)
and choose \(j=M+2\) in \eqref{eq:control}. At a given sample put
\(m=\lceil\max_i a_i\rceil\), using the five witnesses for either
product. Since \(m\le2\prod_i a_i\) and \(U_a\) increases with both
the entries and \(a\), that product in absolute value is
\(O(m^{-j}R_m)\). Summing over \(m\) gives \eqref{eq:tight} by
\eqref{eq:soft} and \(\sum_{m\ge1}m^{-2}<\infty\).

Off \(E_\eta\) the number of entries at each site is at most
\(2/\eta\). The normalized mass of this set is \(O_\eta(1)\) by
\eqref{eq:soft} with \(d_0=0\), \(m=\lceil1/\eta\rceil\).
On the resulting compact cubes all tests are bounded and Lipschitz,
and \(1-\log_i X\le\log(3)/L\). The cost of switching the lengths is
\(O_\eta(1/L)\). The number of discarded samples with a repeated
prime \(p\ge X^\eta\) at any position is at most
\(5\sum_{p\ge X^\eta}3X/p^2\ll X^{1-\eta}\).
As \(WB^5\le L^6\) eventually, their contribution tends to zero.
Now let \(\eta\) decrease to zero using \eqref{eq:tight}.
\end{proof}

\paragraph{Verification of the test class.}
Any smooth difference \(\Lambda_{F(u+\cdot)}(T)\) satisfies
\eqref{eq:control} with \(d_0=1\), uniformly for \(u\ge0\) with
\(u+\|T\|_1\le2\). Indeed one can also impose \(a\delta\le1\)
for any lower bound \(0<\delta\le1\) on the entries. For \(j=0\)
take \(a=1/\delta\) and bound the subset sum trivially. For
\(j>0\) take \(a=1\) if there is no entry below one. Otherwise
remove a smallest entry \(t<1\). The mean value theorem bounds the
difference by \(t\) times the absolute difference for \(F'\) on the
remaining list, at a point between \(u\) and \(u+t\). Use induction
with \(j-1\) and lower bound \(t\). The factor \(at\) is exactly
\(\min(at,1)\).

Absolute values preserve control. Products preserve it because the
case \(j=0\) bounds any additional test by a fixed divisor power.
For a fixed number of ordered marks with factors
\(t^i/(i-1)!\), \(i\ge1\), apply the bound on the remaining list,
possibly translating the test by the sum of the marks. Each marked
factor is at most \(2^i\min(at,1)\) on \([0,2]\).
Use the witness for a largest summand and absorb the number of
choices into a fixed power of \(D(T)\). The indicator of the empty
list is also controlled. These observations cover all the tests
used below. In a fixed dimension they are finite sums or products of
smooth functions and their absolute values, so the Lipschitz
condition on compact cubes holds as well.

\begin{corollary}\label{cor:discard}
Let \(\mathcal U\) be an event on \(\mathcal C_X\). Suppose that
along a sequence of scales, for each fixed \(\eta>0\), we have
\(\E_X\ind_{\mathcal U}\ind_{\{\min T(i)\ge\eta\ \forall i\}}=o_X(1)\).
For any fixed product \(V\) as in Lemma~\ref{lem:control},
\(\E_X\ind_{\mathcal U}|V|=o_X(1)\) on this sequence.
\end{corollary}
\begin{proof}
Off \(E_\eta\), all the entries of \(T(i)\) are at least
\(\eta/2\), since \(i\le X^2\). There \(V\) is bounded in terms of
\(\eta\) and the fixed tests. On \(E_\eta\) apply \eqref{eq:tight},
and then let \(\eta\downarrow0\).
\end{proof}

%% file: centering.tex
\section{Comparison at one position}\label{sec:centre}

Write \(S(F)=\sup\supp F\) on the nonnegative axis, with \(S(0)=0\),
and \(J(F)=\int_0^1 F'(t)^2\,\dd t\). A position \(v=n+h_v\)
will be left free. Fix four controlled, locally Lipschitz tests
\(A_i\) for \(i\ne v\), and put
\[
    A=\prod_{i\ne v}A_i(T(i)),\qquad A_X=\prod_{i\ne v}A_i(T_X(i)).
\]
Call these four tests short if at each position there is an expansion
\begin{equation}\label{eq:short}
 A_i(T_X(i))=\sum_{q_i,q_i'\mid i}\alpha_{i,X}(q_i,q_i'),
 \qquad q_iq_i'\le X^{a_i}\ \text{on the support},
 \qquad \sum_{i\ne v}a_i<1 ,
\end{equation}
with fixed \(a_i\ge0\), uniformly bounded coefficients independent of
\(n\), and \(q_i,q_i'\) squarefree. The case \(q_i'=1\) suffices for
one of our applications. For a square \(A_i=\Lambda_{F_i}^2\)
we can take \(a_i=2S(F_i)\).

\begin{proposition}\label{prop:center}
Assume GEH. For four short tests as above and any controlled, locally
Lipschitz test \(G\) with \(G\ge0\) on lists of total one and
\(\PP G<\infty\), we have
\begin{equation}\label{eq:centred}
            \E_X A\,G(T(v))=(\PP G)\E_X A\,P(v)+o_X(1).
\end{equation}
In particular two tests \(G\) of the same mass may be interchanged
with an error \(o_X(1)\), even if \(A\) changes sign.
\end{proposition}

\subsection{The distribution input}\label{sub:centre}
For a finitely supported \(F\) and \((a,q)=1\) write
\[
  \Delta(F;a,q)=\sum_{m\equiv a\bmod q}F(m)
              -\frac1{\varphi(q)}\sum_{(m,q)=1}F(m).
\]
We say a family \(F=F_X\) has the required distribution if for
every fixed \(0<\vartheta<1\) and \(D\ge1\),
\begin{equation}\label{eq:dist}
 \sum_{q\le X^\vartheta}\max_{(a,q)=1}|\Delta(F_X;a,q)|
                 \ll_{\vartheta,D} X L^{-D}.
\end{equation}
GEH as used here gives \eqref{eq:dist} for \(F_X=\alpha*\beta\),
ordinary Dirichlet convolution. The inputs are supported on
\([N,2N]\) and \([M,2M]\), where \(NM\asymp X\),
\(X^\epsilon\le N,M\le X^{1-\epsilon}\) for some fixed \(\epsilon>0\),
and satisfy bounds \(O(\tau(m)^C L^C)\) at \(m\ge1\) for fixed \(C\).
For every fixed \(D\) the second factor must satisfy
\begin{equation}\label{eq:sw}
 |\Delta(\beta\ind_{(\cdot,r)=1};a,q)|
   \ll_D \tau(qr)^{O_D(1)} M L^{-D}
\end{equation}
for all \(q,r\ge1\) and primitive classes. The coefficients and
lengths may depend on \(X\). We use the full range below one in
\cite[Claim 2.6, (6)--(8)]{P8b}, so one can leave fixed slack both
in \(\epsilon\) and in \(\vartheta\). Since there are finitely many
classes for each modulus, the sum of maxima is equivalently bounded by
proving the same bound uniformly over simultaneous choices \(a=a(q)\).

We use two consequences concerning ordinary primes.
First, the prime indicator restricted to any interval in \([M,2M]\)
satisfies \eqref{eq:sw}. Apply Siegel--Walfisz
\cite[Theorem 11.5]{Kedlaya} at the endpoints and use
\(\log M\asymp L\). The unit average is the average over all
primitive classes. Removing prime divisors of \(r\) costs at most
\(2\omega(r)\le 2\tau(qr)\), absorbed since \(M\ge X^\epsilon\).
This is the prime factor used in \cite[p.~29, proof of (63)]{P8b}.

Second, the prime indicator on \(I_v=(X+h_v,2X+h_v]\) has
\eqref{eq:dist} under GEH. This is the prime case of
\cite[(63)]{P8b}, using Proposition 2.7 there. To clarify the passage
from the von Mangoldt version (4), take
\(\vartheta<\beta_0<1\) and use EH at a fixed level
\(\vartheta'\) with \(\beta_0\vartheta'>\vartheta\).
For every endpoint in \([X,3X]\), sum dyadic estimates down to
\(X^{\beta_0}\). The shorter initial segment costs
\(O((X^{\beta_0}+X^\vartheta)L^{O(1)})\) by counting residue
classes and using \(q/\varphi(q)\le\tau(q)\) and
\begin{equation}\label{eq:divmoment}
        \sum_{q\le X}\frac{\tau(q)^C}{q}\ll_C L^{O_C(1)}
\end{equation}
from \cite[(2)]{P8b}. Endpoint rounding costs
\(O(X^\vartheta L^2)\). For the set \(E\) of proper prime powers
up to \(3X\), let \(m_q\) be its largest occupancy of any residue
class modulo \(q\). Counting ordered pairs of distinct members gives
\[
   \sum_{q\le X^\vartheta}m_q(m_q-1)
      \le\sum_{\substack{u,v\in E\\u\ne v}}\tau(|u-v|)
      \ll X^{1+o(1)} .
\]
Thus \(\sum m_q\ll X^\vartheta+X^{(1+\vartheta)/2+o(1)}\)
by Cauchy--Schwarz. This covers the unit averages too, and remains
negligible after multiplication by \(L\). Partial summation with
\(1/\log t\) on \(I_v\) gives the assertion. The sum of the errors
can be bounded inside the partial summation integral, so no maximum
over endpoints is required in EH.

\subsection{A distinguished prime factor}\label{sub:proxy}
Fix \(\eta=1/(j+2)\), \(j\ge0\) integral. Say that \(m\) is rough
if all its prime factors are at least \(X^\eta\).
Let \(G_\eta(T)=G(T)\ind_{\min T\ge\eta}\). We first construct a
bounded weight \(F_X\), supported on the rough members of \(I_v\),
with \eqref{eq:dist} and
\begin{align}
 c_X(G,\eta):=\frac{L}{X}\sum_m F_X(m)&\ \longrightarrow\ \PP G_\eta ,
                 \label{eq:intensity}\\
 \E_X^0 A_X\big(F_X(v)-G_\eta(T_X(v))\big)&=o_X(1).
                 \label{eq:approx}
\end{align}
Here \(F_X\) is allowed to depend on \(v,G,\eta\). Its construction
uses the interval decomposition of \cite[Section 4.5]{P8b} with
just one distinguished prime. This keeps all cutoffs on the other
factors within a single coefficient of the convolution.

Put \(\delta=L^{-10}\). Use intervals \([N,(1+\delta)N)\)
with \(N=(1+\delta)^i\), \(i\ge0\), that meet
\([X^\eta,X^{1-\eta/2}]\). There are \(O(L^{11})\) such intervals.
For each of them put \(M=X/N\). For all sufficiently large \(X\),
\[
       X^{\eta/2}\le N,M\le X^{1-\eta/2}.
\]
In the interval for \(N\), keep only rough integers \(u>1\)
with \(X^\eta\le u\le X^{1-\eta/2}\), and give them coefficient
\[
 \alpha_N(u)=\frac{G(\{1-\log_X u\}\cup T_X(u))}{1+\omega(u)}.
\]
Let \(\beta_N\) be the indicator of primes satisfying
\[
     p\ge X^\eta,\qquad X+h_v<Np,\qquad (1+\delta)Np\le2X.
\]
Extend both coefficients by zero. The second support is an interval
cut on primes in \([M,2M]\), so \eqref{eq:sw} applies. All the
coefficients are bounded for fixed \(G,\eta\) since there are only
boundedly many entries on compact cubes. Define
\begin{equation}\label{eq:proxy}
     F_X=G(\{1\})\ind_{\Prime\cap I_v}+\sum_N\alpha_N*\beta_N .
\end{equation}
Each convolution has \eqref{eq:dist} by GEH, with arbitrary logarithmic
saving. The estimate is uniform among the intervals. Indeed for
each \(X\) one can choose the interval maximizing the left hand side
of \eqref{eq:dist} and apply GEH to that family. Summing the bounds
and adding the prime term gives \eqref{eq:dist} for \(F_X\).

All products counted lie in \(I_v\) and are rough. There are at most
\(2/\eta\) choices of the distinguished prime and each complementary
factor belongs to one interval, so \(F_X\) is bounded even at repeated
factors. Set \(R=\lceil4X\delta\rceil+24\). If
\(X+R<m\le2X-R\) is squarefree, composite and rough, every prime
\(p\mid m\) is counted. Indeed \(u=m/p\) lies between \(X^\eta\)
and \(2X^{1-\eta}\le X^{1-\eta/2}\). Its interval satisfies
\(Np>m/(1+\delta)>X+h_v\) and
\((1+\delta)Np\le(1+\delta)m\le2X\).
Also \(1+\omega(u)=\omega(m)\) and
\[
   \big|(1-\log_X u)-\log_X p\big|=\log_X m-1\ll 1/L .
\]
The Lipschitz bound, summed with the indicated denominator, gives
\(F_X(m)=G(T_X(m))+O_{G,\eta}(1/L)\).
The analogous assertion holds for a prime \(m\) by the first term.

The unrestricted mean \(L/X\) times the sum of \(G(T_X(m))\)
over rough squarefree \(m\in I_v\) tends to \(\PP G_\eta\).
This is the ordered-prime integral immediately after
\cite[(64), p.~30]{P8b}, summed over finitely many lengths.
The ordered domains give \(1/k!\) by symmetry, with the prime
term evaluated at \(1\). The same formula with test \(1\)
bounds the normalized count for fixed \(\eta\). The endpoint strips
and rough square factors cost \(O_{G,\eta}(L(\delta+X^{-\eta}))\)
in this mean. This proves \eqref{eq:intensity}.

For \eqref{eq:approx} choose a smooth test \(J_\eta\) equal to one
at zero and zero for \(t\ge\eta\). Then
\(\Lambda_{J_\eta}(T_X(v))=1\) on rough inputs. Insert its square
there. Lemma~\ref{lem:control} gives bounded absolute first and second
moments of \(A_X\Lambda_{J_\eta}(T_X(v))^2\) under \(\E_X^0\).
Use the first moment on the interior. The mass under \(\E_X^0\)
of the endpoint strips and the relevant square factors is
\(O(L^6(\delta+X^{-\eta}))=o(1)\), so Cauchy--Schwarz with the second
moment handles both exceptions. This proves \eqref{eq:approx}.

\subsection{The common divisor sum}

\begin{proof}[Proof of Proposition~\ref{prop:center}]
Expand \eqref{eq:short} and retain tuples \(\boldsymbol q=(q_i,q_i')_{i\ne v}\)
of nonzero coefficient for which at least one \(n\in\mathcal W_X\)
satisfies all divisibilities. Put
\[
 Q(\boldsymbol q)=W\prod_{i\ne v}\lcm(q_i,q_i'),\qquad
 \alpha(\boldsymbol q)=\prod_{i\ne v}\alpha_{i,X}(q_i,q_i').
\]
All prime factors of the four least common multiples exceed \(w\).
A prime common to two of them would divide a nonzero difference
of shifts, hence would be at most five. The four are thus pairwise
coprime and coprime to \(W\). The same argument shows that \(v\)
is a unit modulo their product. Together with the wheel this gives
a single primitive class \(a(\boldsymbol q)\bmod Q(\boldsymbol q)\)
for \(v\) in \(I_v\), and the condition is sufficient as well as
necessary. There are at most \(\tau(Q)^{10}\) tuples for each \(Q\),
since every divisor in the tuple divides \(Q\). Fix \(\vartheta\)
strictly between \(\sum a_i\) and one. Then \(Q\le X^\vartheta\)
eventually since \(W\le L\).

For \(F_X\) from \eqref{eq:proxy} write
\(e_Q=\max_{(a,Q)=1}|\Delta(F_X;a,Q)|\).
Counting integers in a class gives \(e_Q\ll_{G,\eta}X\tau(Q)/Q\).
Hence
\[
 \Big(\sum_{Q\le X^\vartheta}\tau(Q)^{10} e_Q\Big)^2
 \ll_{G,\eta}
 \Big(\sum_{Q\le X^\vartheta}e_Q\Big)
        X\sum_{Q\le X}\frac{\tau(Q)^{21}}{Q}.
\]
By \eqref{eq:divmoment} and \eqref{eq:dist}, this makes the total
normalized discrepancy \(o_X(1)\). The nonunits have some common
prime divisor \(p\mid Q\) with \(p\ge X^\eta\). For a fixed \(Q\)
there are at most \(4X^{1-\eta}\tau(Q)\) such integers in the
support. On dividing by \(\varphi(Q)\), including the multiplicity,
and summing, their total unnormalized cost is
\(\ll_{G,\eta} X^{1-\eta}\sum_{Q\le X}\tau(Q)^{12}/Q\).
This is negligible in \eqref{eq:wheel}. Thus by \eqref{eq:approx}
\begin{align}
 \E_X^0 A_X G_\eta(T_X(v))
    &=c_X(G,\eta)\mathcal D_X+o_X(1),\label{eq:pivot}\\
 \mathcal D_X&=\frac{WB^5}{L}
              \sum_{\boldsymbol q}
              \frac{\alpha(\boldsymbol q)}{\varphi(Q(\boldsymbol q))}.
                 \label{eq:common}
\end{align}
The sum in \eqref{eq:common} is over the retained tuples. In
particular it depends on neither \(G\) nor \(\eta\).

To see that this possibly signed sum with its prefactor is bounded,
take \(G(\{t\})=t\), zero on lists of all other sizes, and
\(\eta=1/2\). This test, denoted \(P_*\), is controlled by the
one-mark argument above, and \(\PP (P_*)_\eta=1\). The left hand
side of \eqref{eq:pivot} is bounded by \eqref{eq:tight}, and
\(c_X(P_*,\eta)\to1\). Thus \(\mathcal D_X=O(1)\).
At a squarefree site \(v\) the prime is the only possibility for a
singleton, with \(\log_X v>1\). So on these sites the cutoff leaves
\(P_*\) unchanged. Lemma~\ref{lem:control}, including the deletion
of nonsquarefree samples, gives
\begin{equation}\label{eq:calibrate}
              \mathcal D_X=\E_X A\,P(v)+o_X(1).
\end{equation}
For general \(G\), dropping the cutoff on the left of
\eqref{eq:pivot} costs \(O_G(\eta)\) by \eqref{eq:tight}, the
other tests being fixed. Switch to \(T\) and \(\mathcal C_X\) by
\eqref{eq:switch}. For each fixed \(\eta\), \eqref{eq:intensity} and
boundedness allow \(c_X(G,\eta)\) to be replaced by \(\PP G_\eta\).
As \(j\to\infty\), \(\PP G_\eta\to\PP G\) by monotone convergence.
Now \eqref{eq:calibrate} proves \eqref{eq:centred}.
\end{proof}

\subsection{Normalization by a prime}
For smooth compactly supported \(F_i,G_i\) with
\(\sum_{i\ne v}(S(F_i)+S(G_i))<1\), the formula we use is
\begin{equation}\label{eq:primeinput}
  \E_X P(v)\prod_{i\ne v}\Lambda_{F_i}(T(i))\Lambda_{G_i}(T(i))
     =\prod_{i\ne v}\int_0^1 F_i'(t)G_i'(t)\,\dd t+o_X(1).
\end{equation}
Indeed, choose an EH level strictly above the support sum by
\cite[Proposition 2.7]{P8b}. Apply \cite[Theorem 3.5(i), (26)]{P8b}
on the wheel, using the raw divisor sums. The prime weight there
is \((\log v)P(v)\). On dividing by \(L\) the main prefactor
\(B^{-4}X/\varphi(W)\) becomes \(X/(WB^5)\).
The lower endpoint \(n=X\), if present, contributes
\(O(X^{-1+o(1)})\) after normalization by the divisor bound.
On squarefree inputs \(P_*(T_X(v))=(\log_X v)P(v)\), and on the
remaining inputs the prime weight divided by \(L\) is dominated by
\(P_*(T_X(v))\). Thus Lemma~\ref{lem:control} gives
\eqref{eq:primeinput}. In particular, for four squares with
\(2\sum_{i\ne v} S(F_i)<1\), Proposition~\ref{prop:center} yields
\begin{equation}\label{eq:free}
 \E_X G(T(v))\prod_{i\ne v}\Lambda_{F_i}(T(i))^2
       =(\PP G)\prod_{i\ne v}J(F_i)+o_X(1).
\end{equation}
The same conclusion applies to the absolute values in the following
sections as soon as the indicated integral is finite.

%% file: columns.tex
\section{Logarithmic moments with three additional weights}\label{sec:columns}

\subsection{Tests and normalization}
Let \(\Word=(a_1,\dots,a_k)\) be a nonempty list of positive integers,
\(N=\sum a_i\). Define the ordered moment
\begin{equation}\label{eq:J}
  M_\Word(T)=(N-1)!\!
        \sum_{(t_1,\ldots,t_k)\text{ ordering of }T}
          \prod_i\frac{t_i^{a_i}}{(a_i-1)!}.
\end{equation}
It vanishes unless \(T\) has \(k\) entries. On lists of total one,
\(M_{(N)}\) is the singleton indicator, hence agrees with \(P\)
on a squarefree integer. Including all \(k!\) orderings, even when
some exponents coincide, cancels the \(1/k!\) in \eqref{eq:Pi}.
By the Dirichlet integral,
\[
 \PP_s M_\Word=\frac{(N-1)!}{\prod_i(a_i-1)!}
   \int_{\sum t_i=s}\prod_i t_i^{a_i-1}\,\dd t_1\cdots\dd t_{k-1}
     =s^{N-1}.
\]
Here and in such integrals the entries are positive. To see the
formula directly one can integrate the first variable and proceed
by induction, using the beta integral for positive integers.
In particular \(\PP M_\Word=1\).

For a possibly empty prefix \(\pwd=(b_1,\ldots,b_l)\), let
\[
 \tagged_\pwd G(T)=\sum_{(t_1,\ldots,t_l)\ \mathrm{distinct\ entries\ of}\ T}
      \prod_i\frac{t_i^{b_i}}{(b_i-1)!}\,
               G(T\setminus\{t_1,\ldots,t_l\}).
\]
Here distinct refers to indices, and the order matters. Empty prefixes
act as the identity. For lists of exponents, \(|\pwd|=\sum b_i\) denotes degree
and \(\ell(\pwd)\) denotes the number of entries. If \(G\)
vanishes on the empty list, marking the entries in \eqref{eq:Pi} gives
\begin{equation}\label{eq:prefix}
 \PP\tagged_\pwd G
 =\int_{\sum u_i<1}\prod_i \frac{u_i^{b_i-1}\dd u_i}{(b_i-1)!}
              \PP_{1-\sum u_i}G .
\end{equation}
The outer measure has mass \(1/|\pwd|!\), including for the empty
prefix. This identity holds first for nonnegative tests and then for
absolutely integrable tests.

We will also need a uniform majorant when the length \(k\) of a
background list is fixed. In the next two estimates \(T\) is a
positive list of total one. If \(a_i\ge2\), the multinomial theorem,
after taking out \(\prod t_i^2\), shows that
\begin{equation}\label{eq:major}
       M_\Word(T)\le k!\,N^{2k}\prod_{t\in T}t^2\quad (|T|=k).
\end{equation}
Indeed, after replacing each \((a_i-1)!\) in the denominator by
\((a_i-2)!\), each ordered term is bounded using
\((\sum t_i)^{N-2k}=1\) and \((N-1)!/(N-2k)!\le N^{2k}\).
There exists a fixed smooth \(G_k\), supported in \([0,1/100]\),
such that \(\Lambda_{G_k}(T)\gg_k\prod t_i\) for \(|T|=k\).
Take the \(k\)-fold integral from the right of a nonnegative smooth
function supported there and positive in a neighbourhood of zero.
In the \(k\)-fold difference integrate over
\(0\le u_i\le t_i\), restricting further to \(u_i\le c_k\) for a
sufficiently small fixed \(c_k\). This proves the assertion.
In particular \(M_\Word\ll_k N^{2k}\Lambda_{G_k}^2\).
For \(P\), any test equal to one at zero and supported in
\([0,1/100]\) gives a square majorant. All ordered moments are
controlled in the sense of \eqref{eq:control}, since, up to a scalar,
they are prefix sums applied to the indicator of the empty list.

Fix two distinct coordinates \(v,v'\). Fix a smooth function
\(0\le\psi\le1\) on the nonnegative axis, supported in \([0,1]\)
and equal to one on \([0,1/2]\). For \(0<h<1/4\), put
\[
   \Psi_h(t)=\psi(16t/h),\quad
   U_h=\prod_{i\ne v,v'}\Lambda_{\Psi_h}(T(i))^2,\qquad
   M=J(\Psi_h)^3\asymp h^{-3}.
\]
For the moment \(Y\) denotes either \(P\) or \(M_{\boldsymbol\gamma}\) for
a list of length \(k\), total degree \(N\) and entries at least two.
For \(P\) use \(k=1\) and interpret \(P(T)\) as the singleton
indicator on lists of total one. Introduce
\begin{equation}\label{eq:V}
 V_X(\Word;Y)=\E_X U_h\,Y(T(v'))\,M_\Word(T(v)).
\end{equation}
The other three weights are identical when we interchange \(v,v'\).
By \eqref{eq:free} and \eqref{eq:major},
\begin{equation}\label{eq:Vbound}
   \limsup_X V_X(\Word;Y) \ll_k N^{2k} M.
\end{equation}
The free coordinate here is \(v\), while \(v'\) is majorized by a
short square. No constant depends on the length of \(\Word\).
For fixed data the small-factor cutoff in this application is
justified by Lemma~\ref{lem:control}. Indeed the total support cost
of the four squares is at most \(6h/16+2/100<1\).

\subsection{An absolute first moment near an endpoint}
Write \(\chi(t)=\psi(t/2)\), equal to one on \([0,1]\) and
zero on \([2,\infty)\). For \(r\ge5\) put
\[
          H_{r,h}(t)=t^r\chi(t/h)/r!,\qquad
          A_{r,h}=C_0 (r+1)^2(2h)^r/r!
\]
with \(C_0\) a fixed constant large enough that
\(\|H_{r,h}^{(i)}\|_\infty\le A_{r,h}h^{-i}\) for \(i=0,1,2\).
Hereafter \(\chi,\psi\) are fixed.

\begin{lemma}\label{lem:tail}
Uniformly for \(0<s\le1\),
\(\PP_s|\Lambda_{H_{r,h}}|\ll A_{r,h}/h\).
\end{lemma}
\begin{proof}
Write \(H=H_{r,h}\), \(A=A_{r,h}\). For \(s<h\) the cutoff is
identically one at all subset sums. The real quantity
\((-1)^{|T|}\Lambda_H(T)\) is nonnegative by the multinomial
expansion. Its integral is \(s^{r-1}/(r-1)!\), as follows by
expanding over the positive compositions of \(r\), or by
\eqref{eq:mixture} below with the simplex rescaled by \(s\).

Suppose \(s\ge h\). The squared norm in \eqref{eq:isometry} is
at most \(2A^2/h\). The mass with minimum entry at least \(u\)
is \(O(1/u)\) for \(0<u\le s\), by majorizing the indicator by
\(\Lambda_{\psi(\cdot/u)}^2\) and applying \eqref{eq:isometry}.
This handles the minimum at least \(h/4\) by Cauchy--Schwarz.
For \(0<u\le h/4\), mark an entry at most \(u\) and use
\eqref{eq:marked}. The square integral over this event is at most
\[
 \int_0^u\frac{\dd t}{t}\,2h\,t^2 A^2 h^{-4}=A^2 u^2 h^{-3}.
\]
On the band \(u/4\le\min T<u\) the first moment is therefore
\(O((A/h)\sqrt{u/h})\). The sum over \(u=h/4,h/16,\ldots\)
converges with an absolute constant.
\end{proof}

\subsection{A high column}
For a partition \(\lambda\) with \(m_j\) parts of size \(j\) write
\(\ell(\lambda)=\sum m_j\), \(z_\lambda=\prod j^{m_j}m_j!\).
The numbers \(1/z_\lambda\) for \(\lambda\vdash r\) sum to one,
as seen by counting the permutations of \(r\) letters by cycle sizes.
For \(N=|\pwd|+r\) the identity underlying the estimate is
\begin{equation}\label{eq:mixture}
 \sum_{\lambda\vdash r}\frac{M_{(\pwd,\lambda)}(T)}{z_\lambda}
    =(N-1)!\,\tagged_\pwd G_r(T),\quad
 G_r(R)=\sum_{S\subseteq R}(-1)^{|S|}
          \frac{(\sum_{t\in R\setminus S}t)^r}{r!}.
\end{equation}
In the multinomial expansion of \(G_r\), terms missing an entry of
\(R\) cancel. A surviving monomial has one positive exponent \(j_i\)
at every entry, with coefficient \(1/\prod j_i!\).
Grouping by the multiset of these exponents gives the left side.
The factors \(m_j!\) remove the repetitions from ordering equal
exponents. In particular \(G_r(\varnothing)=0\) for \(r>0\).

Equivalently, with \(G_0=\ind_{\{\varnothing\}}\), we have
\[
           rG_r=\sum_{i=1}^r\tagged_{(i)}G_{r-i}.
\]
In each surviving monomial the summation designates one entry of
exponent \(i\), multiplying the coefficient by \(i\). The total
multiplier is \(r\). This recurrence and Newton's recurrence for
\(e_r\) below give the same signed identity without enumerating
partitions.

\begin{proposition}\label{prop:column}
If \(5\le r\le N\) and \(4Nh<1\), then
\begin{equation}\label{eq:col}
 \limsup_X\left|
     \sum_{\lambda\vdash r}\frac{V_X((\pwd,\lambda);Y)}{z_\lambda}
                         -M\right|\ll_k N^{2k+6} Mh^4.
\end{equation}
The implied constant is independent of both \(r\) and \(\pwd\).
\end{proposition}
\begin{proof}
Choose a fixed smooth test \(F_0\) supported in \([0,1/100]\)
with \(J(F_0)=1\), and let \(Y_0=\Lambda_{F_0}^2\).
The free-coordinate formula \eqref{eq:free} at \(v\) gives the
limit \(M\) for the left-hand mean with \(Y_0\) as background.
We compare \(Y\) with \(Y_0\), which have the same single-site mass.

In the right side of \eqref{eq:mixture} split \(u^r/r!\) into
\(H_{r,h}(u)\) and \(u^r/r!-H_{r,h}(u)\), where
\(u=\sum_{t\in R\setminus S}t\). The first portion has absolute value
bounded, after the marking, by
\((N-1)!\tagged_\pwd|\Lambda_{H_{r,h}}|\) by reflection.
Apply \eqref{eq:major} to the background, and use
\eqref{eq:free}, \eqref{eq:prefix} and Lemma~\ref{lem:tail}.
For either background its absolute contribution in the limit superior
is at most a constant depending only on \(k\) times
\begin{equation}\label{eq:tailcost}
 N^{2k} M\, \frac{(N-1)!}{(N-r)!}\frac{A_{r,h}}{h}
 \ \ll\ N^{2k} M\,\frac{(r+1)^2}{r!}(2Nh)^{r-1}
 \ \ll\ N^{2k+6} M h^4 .
\end{equation}
In particular all bounds for the free position are taken before
using any cancellation with a different background.

For the remaining portion define
\[
   \Phi(u)=(1-u)^r(1-\chi((1-u)/h))/r!
      \quad(0\le u\le1)
\]
and extend by zero on \(u\ge1\). It is smooth on the nonnegative
axis and supported in \([0,1-h]\). For the ordered marked primes
\(q_1,\ldots,q_l\), \(Q=\prod q_i\), this portion is represented by
\begin{equation}\label{eq:body}
 (N-1)!\sum_{\substack{q_i\mid v\\q_i\ {\rm distinct\ primes}}}
 \prod_i\frac{(\log_X q_i)^{b_i}}{(b_i-1)!}\!
 \sum_{\substack{d\mid v\\(d,Q)=1}}\mu(d)\Phi(\log_X(Qd)).
\end{equation}
Here \eqref{eq:body} is written in raw lengths. In the expression
with \(T(v)\) the logarithms have base \(v\). To make both the support
and the coefficient bound explicit, put
\(\sig(R)=(-1)^{\ell(R)}\). On a list \(T\) the same test is
\begin{equation}\label{eq:subset}
        (N-1)!\sum_{R\subseteq T}
           \Phi(\|R\|_1)\,(\tagged_\pwd\sig)(R).
\end{equation}
Indeed \(R\) is the union of the marks and the subset used for
the inner difference. The sign is the parity of the number of
unmarked entries in \(R\). Since \(\|T(v)\|_1=1\) on our samples,
the argument of \(\Phi\) is exactly \(1-u\) for the complementary
length \(u\). For \(T_X(v)\) each such \(R\) represents one
squarefree divisor \(Qd\), giving \eqref{eq:body}, also when \(v\)
has repeated prime factors. When \(\|R\|_1\le1\),
\[
  |(\tagged_\pwd\sig)(R)|\le1 .
\]
In fact the first mark has weight at most its length, and the sum
of those lengths is at most one. Induct on the remaining marks.
The test is controlled by the translated difference argument
following Lemma~\ref{lem:control}, applied before combining the subsets.

We now take \(v'\) as the free position. In \eqref{eq:short} the
test at \(v\) costs at most \(1-h\), because \(Qd\le X^{1-h}\).
The three other squares cost \(6h/16\), leaving slack \(5h/8\).
The scalar \((N-1)!\) is fixed throughout this comparison.
Proposition~\ref{prop:center} therefore permits replacing \(Y\)
by \(Y_0\) for the short portion at a cost \(o_X(1)\).
Combining the two endpoint bounds \eqref{eq:tailcost} with the
previous evaluation for \(Y_0\) proves the proposition.
\end{proof}

%% file: algebra.tex
\section{From high columns to two exponents}\label{sec:algebra}

We now explain why the particular averages of moments in
\eqref{eq:col} suffice. After a change of signs, their coefficients
are precisely those of the elementary symmetric functions.
The following argument keeps the losses polynomial in the degree.

Work in the polynomial ring on the formal power sums
\(p_i\), \(i\ge1\), of degrees \(i\), distinct here from the primes
in Section~\ref{sec:main}. Write
\(p_\Word=\prod_i p_{a_i}\), with the empty product equal to one.
Let \(F\) be a real linear functional supported in degrees at most
\(N\). Write \(e_0=1\) and
\[
 e_r=\sum_{\lambda\vdash r}(-1)^{r-\ell(\lambda)}
                         p_\lambda/z_\lambda .
\]
This formula follows by expanding
\(\exp(\sum_{i\ge1}(-1)^{i-1}p_i t^i/i)\).
Differentiating the generating series gives
\(r e_r=\sum_{i=1}^r(-1)^{i-1}p_i e_{r-i}\).
Suppose for all lists \(\pwd\) that
\begin{equation}\label{eq:initial}
  |F(p_\pwd)|\le B_0,\qquad |F(p_\pwd e_r)|\le E
                  \quad(r\ge5).
\end{equation}

Let \(C(a_1,\ldots,a_l)\) be the sum of
\(X_{i_1}^{a_1}\cdots X_{i_l}^{a_l}\) over ordered distinct indices
in the symmetric function ring. In particular
\(C(1^r)=r!e_r\). All calculations can be made formally using
\(C(\varnothing)=1\) and the multiplication rule
\begin{equation}\label{eq:prod}
 p_j C(\Word)=C(\Word,j)+\sum_{i=1}^{l} C(\Word+j\mathbf e_i).
\end{equation}
Here \(\mathbf e_i\) is a coordinate vector. The formula partitions
the possible new index into a fresh one and the \(l\) old ones.
It expresses \(C\) as a polynomial by induction. These identities
can also be checked in any number of variables at least as large as the
degree, where the power sums up to that degree are algebraically
independent by Newton's identities. Put
\(K(\Word;\pwd)=F(p_\pwd C(\Word))\). Throughout this argument a
bound on \(K\) is to hold for \emph{every} prefix \(\pwd\).

\begin{lemma}\label{lem:five}
For arbitrary positive exponents \(a_1,\ldots,a_5\),
\[
      |K(a_1,\ldots,a_5;\pwd)|\le120[6(N+1)]^5 E.
\]
\end{lemma}
\begin{proof}
For \(n\ge4\) and \(d\ge0\) we first have
\begin{equation}\label{eq:columnshift}
 |K(d+1,1^n;\pwd)|\le n!(n+1+2d)E.
\end{equation}
For \(d=0\) use \eqref{eq:initial}. To pass from \(d\) to \(d+1\),
multiply \(C(1^{n+1})\) by \(p_{d+1}\) in \eqref{eq:prod}.
After moving \(C(d+1,1^{n+1})\) to the other side, divide by
\(n+1\) and use the inductive bound with \(n+1\) in place of \(n\).

Consider the derivation \(D_d p_i=i p_{i+d}\), so that
\(D_d C(\Word)=\sum_i a_i C(\Word+d\mathbf e_i)\).
This follows either by differentiating the distinct-index sum or
by induction in \eqref{eq:prod}. Only the second estimate in \eqref{eq:initial}
will enter this lemma. The functional \(F\circ D_d\) satisfies the second inequality of \eqref{eq:initial} with
\(4(N+1)E\) in place of \(E\). Indeed differentiating the prefix
costs \(|\pwd| E\), where \(|\pwd|\) is degree. Differentiating
\(e_{n+1}\) costs \((n+1+2d)E\) by \eqref{eq:columnshift}.
We can assume \(|\pwd|+n+1+d\le N\) by the degree restriction.

More generally, with \(j\) arbitrary entries and \(5-j\) ones the
bound is \(120[6(N+1)]^jE\). Induct on \(j\), starting at
\(5!E\). To specify a new entry \(1+d\), apply the induction
hypothesis to \(F\circ D_d\). Subtract the terms obtained by
differentiating the prefix or a previously specified entry. These
cost at most \(N\) times the preceding bound for \(F\). The terms
differentiating the remaining ones are identical, and their number
is positive. This proves the induction.
\end{proof}

\begin{lemma}\label{lem:contraction}
Let \(r\in\{2,3,4\}\), \(1\le m\le L_0\). Suppose that the bounds for
\(K\) at length \(r\) with entries at least \(L_0\), and at length
\(r+1\) with entries at least \(m\), are \(D\) and \(E'\),
respectively. At length \(r\) with entries at least \(L_0+2m\) the
bound can be replaced by
\[
                    \frac{19}{20}D+65536 E'.
\]
\end{lemma}
\begin{proof}
Fix \(a_i\ge L_0\). On the array
\(K(\Word+m\boldsymbol u;\pwd)\), \(\boldsymbol u\in\mathbb Z_{\ge0}^r\),
let \(S_i\) increment \(u_i\). By \eqref{eq:prod},
\(p_j(S)=\sum_i S_i^j\) acts as insertion of \(jm\) in the
prefix up to an error bounded by \(E'\) at every site. Thus a
product \(p_\lambda(S)\) of \(l\) such operators applied to the array
has absolute value at most \(D+4^l E'\). Indeed the successive
errors cost at most \((1+r+\dots+r^{l-1})E'\).
The prefix may grow, which is why the uniformity in \(\pwd\) matters.

Use the polynomial
\[
 Q_r=e_r^2-c_r e_{r+1}p_1^{r-1},\qquad
          (c_2,c_3,c_4)=(1,1/3,1/6).
\]
In \(r\) variables this is the product of their squares. In the
formal power sums, collecting equal monomials gives the following
coefficient norms.
\[
\begin{array}{crrr}
\toprule
r&d_r&\#\{\lambda:[p_\lambda]Q_r\ne0\}&
             \sum_\lambda |[p_\lambda]\,d_r Q_r|\\ \midrule
2&12&3&8\\
3&72&6&60\\
4&2880&14&2712\\ \bottomrule
\end{array}
\]
For example \(12Q_2=p_1^4-4p_1p_3+3p_2^2\).
All three rows follow by the displayed partition formula for
\(e_r\). In each row the last entry divided by \(d_r\) is at most
\(19/20\), and \(l\le 2r\le8\). Apply \(Q_r(S)\) at the origin.
The entry reached has every exponent increased by \(2m\), and its
absolute value is at most \((19/20)(D+4^8E')\), as required.
\end{proof}

For an integer \(j\ge1\) put \(w_j=2j+1\) and
\[
   R_j(t)=24(19/20)^jB_0+1310720t,\qquad
   \mathcal D_{N,j}= R_j^{\circ3}\big(120[6(N+1)]^5 E\big).
\]
\begin{proposition}\label{prop:merge}
Under \eqref{eq:initial}, whenever every entry of a nonempty list
\(\Word\) is at least \(w_j^3\),
\[
       |F(p_\Word)-F(p_{|\Word|})|\le\ell(\Word)\,\mathcal D_{N,j}.
\]
\end{proposition}
\begin{proof}
The crude bound for \(K\) at length \(r\) is \(r!B_0\) by induction
in \eqref{eq:prod}. For \(r\le4\) this is at most \(24 B_0\).
Starting at \(L_0=m\) and applying Lemma~\ref{lem:contraction}
\(j\) times gives the bound \(R_j(E')\) at threshold \(w_jm\).
Use Lemma~\ref{lem:five} and descend successively through
\(r=4,3,2\), taking \(m=1,w_j,w_j^2\). Now
\(C(a,b)=p_a p_b-p_{a+b}\). Repeatedly merge two entries until
only one is left, with all others in the prefix.
\end{proof}

%% file: transfer.tex
\section{The parity of the five translates}\label{sec:transfer}

For a fixed oriented edge \((v,v')\) of the path \(x,b,y,d,z\)
use the functional
\begin{equation}\label{eq:func}
 F_X(p_\Word)=(-1)^{\ell(\Word)-1}(V_X(\Word;Y)-M)
                           \qquad (|\Word|=N)
\end{equation}
and set it to zero in every other degree. In \(F_X(p_\pwd e_r)\)
the signs of all partitions agree, since the exponent of \(-1\)
is \(\ell(\pwd)+r-1\).
Consequently \eqref{eq:Vbound} and Proposition~\ref{prop:column}
give \eqref{eq:initial} for sufficiently large \(X\), with
\begin{equation}\label{eq:size}
   B_0=C_k (N+1)^{2k+6}h^{-3},\qquad E=C_k(N+1)^{2k+6}h .
\end{equation}
For each \(N,h,k\) there are only finitely many inequalities of
degree \(N\), including the allowed backgrounds. Take \(C_k\)
larger than the constants in the limiting bounds. The threshold
for \(X\) can depend on all three parameters.

Take
\begin{equation}\label{eq:parameters}
           h=(99/100)^j,\qquad N=w_j^5,\qquad w_j=2j+1.
\end{equation}
Then \(4Nh<1\) for large \(j\). For fixed \(k\),
\begin{equation}\label{eq:rapid}
              N^A\mathcal D_{N,j}\longrightarrow0
                      \qquad\text{for every fixed } A>0 .
\end{equation}
To see this, substitute \eqref{eq:size} in the three iterations of
\(R_j\). The result is bounded by a fixed polynomial in \(j\)
times the sum of two geometric terms,
\[
       (99/100)^j+
       \left(\frac{19}{20}\left(\frac{100}{99}\right)^3\right)^j .
\]
Both ratios are less than one. There is no loss from the number of
partitions of \(N\) in this estimate.

\begin{lemma}\label{lem:twice}
Work along a sequence \(X\to\infty\) on which no member of
\(\mathcal C_X\) satisfies either clause of Theorem~\ref{thm:five}.
Fix positive integers \(l,k\) of
the same parity. For lists \(\Word,\pwd\) of lengths \(l,k\),
each of degree \(N\) and with every entry at least \(w_j^3\),
\[
 \limsup_X \E_X U_h M_\Word(T(v)) M_\pwd(T(v'))
                   \ll_{k,l,A} N^{-A}
\]
for all fixed \(A>0\), uniformly in the lists as \(j\to\infty\).
\end{lemma}
\begin{proof}
Denote the displayed mean by \(V_{\Word,\pwd}\), and use \(P\)
as a subscript for the single exponent \(N\). The absence of the
given pair implies \(V_{P,P}=0\) identically on this sequence. Apply Proposition~\ref{prop:merge} first with \(v'\)
as the moment site and \(v\) as the prime background. This gives
\[
       (-1)^{k-1}(V_{P,\pwd}-M)=V_{P,P}-M+O_k(\mathcal D_{N,j}).
\]
Apply it again with \(v\) as the moment site and \(\pwd\) as the
background. Now
\[
       (-1)^{l-1}(V_{\Word,\pwd}-M)
                   =V_{P,\pwd}-M+O_l(\mathcal D_{N,j}).
\]
In each use take the constants for the corresponding background.
The three additional squares are unchanged. The two signs multiply
to one. Thus \(\abs{V_{\Word,\pwd}-V_{P,P}}\) is bounded by the
sum of the two errors. First let \(X\to\infty\) for this \(j\),
then use \eqref{eq:rapid}.
\end{proof}

Here is an elementary covering observation to pass from the moments
to factor lists. Consider a list \(T=(t_1,\dots,t_l)\) of total one with \(t_i\ge\eta>0\).
Fix \(j\) sufficiently large that \(d=w_j^3\) satisfies
\(d+l\le(N-l)\eta\). We claim that for some permitted \(\Word\)
\begin{equation}\label{eq:coverage}
                 M_\Word(T)\ge\frac{\eta^l}{(N+1)^l}.
\end{equation}
To see this, set \(D_n(s)=s^n/n!\). Start with \(n=N-l\) and
split the current sum \(s=x+y\) into the first entry \(x\) and
the sum \(y\) of the rest. Choose a largest term \(D_i(x)D_{n-i}(y)\)
of the binomial expansion of \(D_n(s)\). This term is at least
\(D_n(s)/(n+1)\). Comparing with the adjacent terms gives
\[
        (i+1)s\ge nx,\qquad (n-i+1)s\ge ny .
\]
At an endpoint the missing comparison is automatic. If \(y=0\)
choose \(i=n\). At a stage with \(m\) remaining entries, maintain
\((d+m)s\le n\eta\), true initially. Then \(i+1\ge d\), and if
\(y>0\) we have \(y\ge\eta\) and
\[
        (n-i)\eta\ge (d+m)y-\eta\ge (d+m-1)y .
\]
Use \(i+1\) as the next exponent and repeat with \(n-i,y\).
The resulting list has degree \(N\). The retained product of
divided powers is at least \(1/((N-l)!(N+1)^l)\).
Multiplication by \((N-1)!\prod t_i\) gives \eqref{eq:coverage}
from a single ordering in \eqref{eq:J}.

\begin{proposition}\label{prop:signs}
On the sequence of Lemma~\ref{lem:twice}, fix \(\eta>0\)
and restrict to the members of
\(\mathcal C_X\) with every entry of every list at least
\(\eta\). In the normalization \eqref{eq:wheel}, the mass on which
the five signs \((-1)^{|T|}\) fail to alternate tends to zero.
\end{proposition}
\begin{proof}
There are only finitely many possible lengths on this set.
Fix an edge and two lengths of the same parity. For large \(j\)
each of the three other squares is exactly one here.
Apply \eqref{eq:coverage} at both ends, majorize the maximum by the
sum over all pairs of permitted lists, and apply Lemma~\ref{lem:twice}.
There are at most \((N+1)^{l+k}\) pairs of lists. Thus the upper
limit of the mass in question is
\(O_{\eta,l,k,A}((N+1)^{2(l+k)}N^{-A})\). Take \(A>2(l+k)\) and
let \(j\) tend to infinity. Sum over the finitely many choices.
\end{proof}

It follows from Corollary~\ref{cor:discard} that we may impose
alternation in any of our fixed products at cost \(o_X(1)\) in
absolute mean. For a prime indicator use \(P_*\) on squarefree
integers. No test in this application depends on the integer scale.

%% file: detection.tex
\section{Detection of three primes}\label{sec:detect}

For an integrable function \(f\) on \([0,1]\) put
\[
     F_f(t)=\int_t^1 f(u)\,\dd u,\qquad T_f=\Lambda_{F_f},
         \qquad f^*(t)=f(1-t).
\]
The operator \(T_f\) acts on nonempty lists of total length one.
For the smooth \(f\) vanishing near \(1\) that occur in the sieve
estimates, \(F_f\) extends smoothly by zero to \(t\ge1\).
The linear function \(1-t\) has zero differences of order at least
two. Thus \(T_1=P\) on squarefree integers, and
\begin{equation}\label{eq:reflect}
       T_{f^*}(T)=(-1)^{|T|+1}T_f(T)
\end{equation}
by \eqref{eq:mark}. The constant from the change of primitive has
zero difference on a nonempty list. In particular, when \(|T|\)
is odd, the reflected test has the same value.

\subsection{Two tests with small absolute overlap}
Take \(0<\sigma<1/100\) and put \(V(t)=\psi(t/\sigma)\),
using the cutoff of Section~\ref{sec:columns}. Write \(v=-V'\), so
\(F_v=V\) on \([0,1]\), \(\int_0^1v=1\) and \(J(V)=J(\psi)/\sigma\).
Suppose \(0\le H\le1\) is smooth and supported on
\([1/2-8\sigma,1/2+8\sigma]\). Then \(J(F_H)\le16\sigma\).
The product of the two square norms stays bounded. To make the
absolute mixed moment small we use the distribution of marked
factors under the two squares.

\begin{lemma}\label{lem:separate}
Let \(K>0\), \(a=e^{-K^2}/16\) and \(\sigma=a/1000\). Uniformly in
the above \(H\),
\[
    \PP |T_H T_v|\le
       \frac{(3+16\log4)(J(\psi)+16)}{2K}.
\]
\end{lemma}
\begin{proof}
Let \(Z\) count the entries of \(T\) in \(I=(a,1/16)\), of
logarithmic measure \(L_0=\int_I\dd t/t=K^2\).
For \(f=v,H\), write \(c_v=1\), \(c_H=2\) and \(J_f=\int_0^1 f^2\).
Marking a single entry in \eqref{eq:marked} gives
\[
                   \PP(Z T_f^2)=c_f L_0 J_f.
\]
In fact, for \(v\) only the first copy of \(f(u)-f(u+t)\)
survives, and for \(H\) the two copies have disjoint supports
inside \([0,1-t]\).

With two distinct marks \(t,t'\in I\), the shifts are
\(0,t,t',t+t'\). If \(t'\notin(t/2,2t)\), the distance between
different shifts is at least \(a/2\). For \(H\) all four copies
are disjoint inside \([0,1-t-t']\), and for \(v\) only the first
survives. Thus the second difference has squared norm \(c_f^2J_f\).
In every case it has squared norm at most \(16J_f\) by the
triangle inequality. The exceptional interval has logarithmic measure
at most \(\log4\) for each \(t\). Counting the marks in order gives
\[
     \PP\big(Z(Z-1)T_f^2\big)
             \le L_0\big(c_f^2 L_0+16\log4\big)J_f,
 \qquad
     \PP\big((Z-c_fL_0)^2T_f^2\big)\le C L_0 J_f
\]
with \(C=2+16\log4\). Neither computation requires division by
\(J_f\). Both marks together have size less than one.

Insert \(L_0\le|Z-L_0|+|Z-2L_0|\) in the mixed integral.
Apply \(2|xy|\le p x^2+p^{-1}y^2\) first with \(x=(Z-L_0)T_v\),
\(y=T_H\), \(p=\sigma/K\), and then with \(x=(Z-2L_0)T_H\),
\(y=T_v\), \(p=1/(\sigma K)\). Consequently
\[
  2K^2\PP|T_H T_v|
   \le K(C+1)(\sigma J_v+J_H/\sigma)
   \le K(C+1)(J(\psi)+16).
\]
\end{proof}

\subsection{The positive mean}
Take \(\theta(t)=\psi(100t)\), supported in \([0,1/100]\)
with \(\theta(0)=1\). By Lemma~\ref{lem:separate} we can fix
\(K\) large enough, with \(\sigma\) as in the lemma, that
\begin{equation}\label{eq:strict}
                J(\theta)^2\PP |T_H T_v|<1
\end{equation}
for every \(H\) in the lemma. Choose smooth \(f,g\) with values in
\([0,1]\) such that
\[
\begin{array}{lll}
 f+f^*=1,&f=1\text{ on }[0,1/2-\sigma],&
                 f=0\text{ on }[1/2+\sigma,1],\\
 &g=1\text{ on }[0,1/2-8\sigma],&
                 g=0\text{ on }[1/2-6\sigma,1].
\end{array}
\]
For example, for a smooth step \(R\) from one to zero across
\([1/2-\sigma,1/2+\sigma]\) take
\(f=(R+1-R^*)/2\), and take a smooth step across the indicated
interval for \(g\). Now \(H=1-g-g^*\)
meets the hypotheses of the lemma. Take \(\rho(t)=\psi(8t/\sigma)\), supported in
\([0,\sigma/8]\) with \(\rho(0)=1\), and put
\[
                 U=\Lambda_\rho(T(b))^2\Lambda_\rho(T(d))^2 .
\]
These two weights are fixed through the rest of the proof.

\begin{proof}[Proof of Theorem~\ref{thm:five}]
Suppose that along an unbounded sequence of scales no member of
\(\mathcal C_X\) has either configuration of Theorem~\ref{thm:five}. The tests just chosen stay
fixed. Apply \eqref{eq:primeinput} to the mean
\[
 \mathcal A_X=\E_X U P(y)
       T_f(x)T_v(x) T_g(z)T_v(z).
\]
Here \(T_f(x)\) denotes evaluation on \(T(x)\), and similarly at other
sites. The total support is at most
\[
   (1/2+\sigma)+(1/2-6\sigma)+2\sigma+4\sigma/8<1 .
\]
Both inner products \(\int fv,\int gv\) are one. Therefore
\begin{equation}\label{eq:positive}
                      \mathcal A_X=J(\rho)^2+o_X(1).
\end{equation}
On the alternating set, \(P(y)=1\) implies both endpoint lists have
odd cardinality. By \eqref{eq:reflect},
\[
                 2T_f(x)=P(x),\qquad
                 2T_g(z)=P(z)-T_H(z).
\]
Also \(P(x)T_v(x)=P(x)\).
Let \(D(n)\) be the integrand defining \(\mathcal A_X\).
At an alternating sample with \(P(y)=1\), our exclusion of
\(x,y,z\) all prime gives \(P(x)P(z)=0\). Hence
\[
       4D(n)=-U P(x)P(y)T_H(z)T_v(z).
\]
This equality also holds when \(P(y)=0\). Let
\(\mathcal U\) be the event that the signs fail to alternate.
The prime indicators are bounded by \(\Lambda_\theta^2\) on the
sample space, so pointwise
\[
 4D(n)\le
 U\Lambda_\theta(T(x))^2\Lambda_\theta(T(y))^2
          |T_H(z)T_v(z)|+4\ind_{\mathcal U}|D(n)|.
\]
By Proposition~\ref{prop:signs} and Corollary~\ref{cor:discard}
the last term has mean \(o_X(1)\). The four squares outside \(z\)
in the first term cost at most \(4/100+4\sigma/8<1\).
Its remaining test has finite mass by Lemma~\ref{lem:separate}.
Taking means, applying \eqref{eq:free} and using \eqref{eq:positive},
we obtain
\[
          4J(\rho)^2\le J(\rho)^2J(\theta)^2\PP |T_H T_v|.
\]
This contradicts \eqref{eq:strict}, since \(J(\rho)>0\).
\end{proof}

%% file: verification.tex
\section{Verification and hypotheses}\label{sec:verification}

The only conjecture used is GEH. In particular, the comparison
\eqref{eq:pivot}--\eqref{eq:calibrate} avoids a separate asymptotic
evaluation of a signed divisor sum. No hypothesis on zeros of
\(L\)-functions is needed.

The Lean~4 development \cite{Formal} uses the namespace
\texttt{GapAlternative}. The declaration \texttt{five\_positions}
asserts Theorem~\ref{thm:five}, including the wheel and the
simultaneous squarefree restrictions.
The declaration \texttt{gap\_alternative\_explicit} asserts
Theorem~\ref{thm:main}, using lower limits of differences of
enumerated primes in the extended natural numbers. Its arguments
are \texttt{GEH} and the following seven propositions. The two
entries invoking Proposition~2.7 of \cite{P8b} are themselves
implications from GEH.

\begin{center}
\small
\begin{tabular}{@{}lp{.67\linewidth}@{}}
\toprule
Lean argument type & Mathematical input\\
\midrule
\texttt{PositiveSieve50} & \eqref{eq:soft}, the positive estimates
in the proof of \cite[Proposition 4.2]{P8b}.\\
\texttt{Isometry67} & Square case of \eqref{eq:isometry},
rescaled from \cite[(67)]{P8b}.\\
\texttt{Prime35} & Raw prime sum with the factor \(\log v/L\),
from \cite[Proposition 2.7, Theorem 3.5(i)]{P8b}.\\
\texttt{DivisorEstimate2} & The divisor moment
\eqref{eq:divmoment}, from \cite[(2)]{P8b}.\\
\texttt{PrimeSW} & Siegel--Walfisz for an interval of primes
in the form \eqref{eq:sw}, as in \cite[p.~29]{P8b}.\\
\texttt{PrimeEH} & \eqref{eq:dist} for primes in \(I_v\), by
\cite[Proposition 2.7, (63)]{P8b} and Section~\ref{sub:centre}.\\
\texttt{OrderedPNT64} & The fixed-cutoff ordered-prime limit
following \cite[(64), p.~30]{P8b}.\\
\bottomrule
\end{tabular}
\end{center}

The formalization proves the comparison for the squares and marked
divisor tests used here, the moment estimates, the finite algebra,
the parity transfer and the final detection argument. The inputs
in the table are explicit hypotheses. They are not proved by the
formalization. Lean's axiom report for the resulting implication
lists \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. In particular this report does not certify GEH
or the correspondence between each literature statement and its
source. Sections~\ref{sec:profiles} and~\ref{sec:centre} give the
mathematical justifications for these specializations.